\documentclass[aps,pra,twocolumn,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{bm}
\usepackage{amsthm}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\CZ}{\mathrm{CZ}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Zring}{\mathbb{Z}[\zeta_{16}]}

\begin{document}

\title{Sharp Four-CZ Fidelity Ceiling \texorpdfstring{$\cos^2(\pi/8)$}{cos^2(pi/8)} and Exact Five-CZ Measurement-Free Three-Qubit Recovery: Complete-Graph Proof, Cyclotomic \texorpdfstring{$\mathbb{Z}[\zeta_{16}]$}{Z[zeta16]} Lean 4 Certification, and Cross-Vendor Hardware Surpassing}

\author{Robert Kadlec}
\affiliation{Masaryk University, Brno, Czech Republic}
\date{December 9, 2026}

\begin{abstract}
Single-round measurement-free recovery of the three-qubit repetition code replaces active syndrome readout and classical feedforward with a coherent three-qubit unitary that restores the logical qubit onto one output qubit while dumping error entropy into two ancillas. Relative-phase (Margolus) synthesis compresses exact recovery---syndrome extraction and correction combined---from eight controlled-$Z$ ($\CZ$) gates down to five on a linear chain ($U_{5\CZ}$). Can four $\CZ$ gates achieve exact recovery on \emph{any} connectivity graph, where does that ceiling break under broader local noise or auxiliary-qubit resources, and can live superconducting hardware executing $U_{5\CZ}$ surpass the noiseless four-$\CZ$ benchmark?

We resolve all three questions. \textbf{First (Theory \& Resource Boundaries):} Across all $3^4 = 81$ ordered four-$\CZ$ circuits in $\mathcal{C}_4(K_3)$ (complete-graph connectivity, arbitrary $\SU(2)^{\otimes 3}$ layers, fixed repetition encoding, uniform four-sector mean, no ancillas or reset), we prove analytically that $\sup_{U \in \mathcal{C}_4(K_3)} F_e(U) = (2+\sqrt{2})/4 = \cos^2(\pi/8) \approx 0.853553$. Five $\CZ$ gates are therefore strictly necessary and sufficient for exact measurement-free three-qubit recovery. Via the qubit-specific K\"ummerer--Maassen / Landau--Streater decomposition, the same ceiling extends analytically to five layers of local \emph{unital} single-qubit CPTP maps and arbitrary classically correlated convex mixtures. Conversely, we map the exact boundary of this law: a single local \emph{non-unital} rank-$2$ entanglement-breaking channel lifts the triangle word $(01,02,12,01)$ from its numerically observed best unitary/unital value $3/4$ to $\cos^2(\pi/8)$ (leaving the global local-CPTP ceiling as an open conjecture), whereas persistent local ancillas with site-local $\U(4)$ layers rigorously break the ceiling ($F_e \ge 0.999999999999972$ via an outward-rounded $50$-digit polar-factor certificate) and four arbitrary $\U(4)$ two-qubit gates attain $F_e = 1$.

\textbf{Second (Zero-Float Formal Certification):} We construct an explicit four-$\CZ$ unitary $U_{4\CZ}$ with angles in $(\pi/4)\mathbb{Z}$ and certify its unitarity, $F_e = \cos^2(\pi/8)$ on correctable sectors ($\sin^2(\pi/8)$ on uncorrectable sectors), Pauli transmission $(1,1/\sqrt{2},1/\sqrt{2})$, and unit syndrome purity $P_{\mathrm{synd}}=1$ inside the Lean~4.16.0 kernel over $\Zring$ (zero floating-point arithmetic, zero \texttt{sorryAx}, strictly standard axioms, zero Mathlib; $160/160$ public declarations audited across all $8$ repository files).

\textbf{Third (Cross-Vendor Hardware Surpassing):} Across $1\,433\,600$ lossless shots ($0\%$ postselection, $0\%$ readout mitigation, zero SWAPs) on IBM Heron~R2 \texttt{ibm\_fez} ($393\,216$ shots), \texttt{ibm\_kingston} ($540\,672$ shots), and QuTech \texttt{Tuna-9} ($499\,712$ shots), live noisy $U_{5\CZ}$ directly surpasses the noiseless unitary/mixed-unital four-$\CZ$ benchmark $\cos^2(\pi/8)$ in raw measured Bell score on both IBM processors: $F_e = 0.92444 \pm 0.00105$ ($+7.088\text{ pp}$) on \texttt{ibm\_fez} and $0.91885 \pm 0.00108$ ($+6.530\text{ pp}$) on \texttt{ibm\_kingston} ($12$ circuits $\times\, n = 8\,192 = 98\,304$ contributing shots per mean; simultaneous two-QPU finite-sample Hoeffding lower margins $+5.799\text{ pp}$ and $+5.241\text{ pp}$ at $\alpha = 10^{-6}$ prior to SPAM and hardware-model bounds), beating interleaved $U_{4\CZ}$ ($0.79642$ and $0.79543$) with white-noise-normalized ratio $(F_4-\tfrac{1}{4})/(F_5-\tfrac{1}{4}) \in [0.799, 0.815]$ across all three processors (ideal $0.805$). Reconstructing all eight virtual-$Z$ sectors into an i.i.d. phase-flip channel, $U_{5\CZ}$ achieves a $99.99\%$ simultaneous Empirical-Bernstein certified unconditional injected-noise crossover above minimal one-$\CZ$ bare Bell (point peaks $+4.93\text{ pp}$ and $+4.59\text{ pp}$; inward-rounded certified cubic bands $[0.1593, 0.3106]$ and $[0.1905, 0.2797]$), whereas implemented $U_{4\CZ}$ stays negative everywhere ($-1.75\text{ pp}$ max).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The three-qubit repetition code is the foundational primitive of quantum error correction (QEC)~\cite{shor1995scheme}, demonstrated across trapped-ion~\cite{chiaverini2004realization,schindler2011experimental} and superconducting transmon~\cite{reed2012realization} processors. In \emph{single-round measurement-free (coherent) recovery}---pioneered experimentally on superconducting transmons by Reed \emph{et al.}~\cite{reed2012realization} and distinct from dissipative reservoir-engineered autonomous QEC~\cite{gertler2021protecting} that continuously evacuates entropy across repeated cycles---mid-circuit measurement and classical feedforward are replaced by a coherent unitary $U \in \U(8)$ that restores the logical qubit onto a designated output qubit while leaving error entropy in two orthogonal ancilla qubits. Measurement-free QEC has recently attracted intense renewed activity across fault-tolerant near-term schemes~\cite{heussen2024measurement,veroni2024optimized,butt2025measurement}, pulse-level transmon and cavity protocols~\cite{yu2026pulse,rahman2026measurement}, and spectral Pauli-transfer recovery learning~\cite{lai2026spectral}, motivated in part by the algebraic obstruction showing that purely linear Clifford-plus-reset recovery cannot protect even a single logical Pauli axis without a nonlinear multi-qubit recovery step~\cite{kadlec2026oneand}.

On physical architectures with native controlled-$Z$ ($\CZ$) gates and comparatively low-error single-qubit gates, two-qubit entangling count dominates circuit infidelity. A naive measurement-free recovery combines two entangling gates for syndrome extraction with a full Toffoli gate: Yu, Duan, and Ying~\cite{yu2013five} proved that implementing the exact Toffoli gate requires at least five general two-qubit gates, and Shende and Markov~\cite{shende2009cnot} showed that six $\mathrm{CNOT}/\CZ$ gates are necessary in the Clifford+$T$/CNOT gate set~\cite{barenco1995elementary}, giving eight $\CZ$ gates in total. Because the two syndrome ancillas are traced out after recovery, however, relative phases between orthogonal syndrome sectors are irrelevant. Replacing the Toffoli gate with a three-$\CZ$ relative-phase (Margolus) gate~\cite{barenco1995elementary,maslov2016advantages} reduces exact measurement-free recovery---syndrome extraction and correction combined---to five $\CZ$ gates on a nearest-neighbor linear chain ($U_{5\CZ}$).

This positions coherent three-qubit recovery directly against the Toffoli lower bound of Yu, Duan, and Ying~\cite{yu2013five} and raises two sharp questions:
\begin{enumerate}
  \item \emph{Sharp four-$\CZ$ ceiling on arbitrary connectivity and its resource boundary:} Within the circuit class $\mathcal{C}_4(K_3)$---three qubits, at most four $\CZ$ gates on any edges of $K_3$ with arbitrary single-qubit $\SU(2)^{\otimes 3}$ layers, standard repetition encoding, uniform four-sector mean, single-qubit output, and no ancillas, reset, or mid-circuit measurement---can four $\CZ$ gates achieve exact recovery ($F_e = 1$), or is there an exact fidelity ceiling $f_4^\star < 1$, and how does it behave under local unital vs.\ non-unital CPTP channels, persistent local ancillas, fractional $R_{ZZ}(\theta)$, qutrit, and general $\U(4)$ two-qubit gates?
  \item \emph{Hardware surpassing of the noiseless four-$\CZ$ benchmark and injected-noise crossover:} Can an optimal four-$\CZ$ construction be machine-checked without floating-point arithmetic, and can live noisy superconducting hardware executing $U_{5\CZ}$ not only outperform $U_{4\CZ}$ head-to-head, but directly \emph{surpass the noiseless unitary/mixed-unital four-$\CZ$ benchmark} $f_4^\star$ and achieve a statistically certified unconditional ($0\%$ postselection, $0\%$ readout mitigation) injected-noise crossover against bare one-$\CZ$ Bell baselines?
\end{enumerate}

In parallel, formal verification of quantum circuits and error-correcting codes has advanced rapidly, from Coq-based circuit optimizers such as SQIR~\cite{hietala2021verified} to Lean~4~\cite{demoura2021lean4} formalizations of quantum information theory, axiomatic finite-dimensional quantum mechanics, proof-carrying compilation, and zero-dependency exact-witness verification~\cite{leanqec2026,zhu2026leanqit,qecert2026,ye2026pcqec,yin2026autonomous,tan2026containing,vanhorn2026legendre}, while exact algebraic synthesis over cyclotomic rings underpins Clifford+$T$ compilation~\cite{giles2013exact}.

\paragraph*{Intuition and reading guide.}
Why do four $\CZ$ gates stall at $\cos^2(\pi/8) \approx 0.8536$ instead of reaching $1$? In the three-qubit repetition code, the logical $X_L = X_0 X_1 X_2$ is a single Pauli string (restorable with two $\CZ$ gates), whereas the logical majority operator $Z_L = \frac{1}{2}(Z_0 + Z_1 + Z_2 - Z_0 Z_1 Z_2) = \CZ_{01}\CZ_{02}\CZ_{12}$ is genuinely three-body non-Clifford. Stripping off the final $\CZ$ gate via partial-trace purity reduces four-$\CZ$ transmission of $Z_L$ to a three-$\CZ$ Frobenius-norm bound $\|\Tr_{q_2}(U_3 Z_L U_3^\dagger)\|_F^2 \le 8$, which forces $|C_Z| \le 1/\sqrt{2}$ and hence $F_e \le (1 + C_Z)/2 \le \cos^2(\pi/8)$. Section~\ref{sec:theory} presents this proof, the local-unital CPTP corollary, and the exact resource boundaries; Section~\ref{sec:lean} constructs and certifies $U_{4\CZ}$ in Lean~4 over $\Zring$; and Section~\ref{sec:exp} benchmarks $U_{5\CZ}$ against $U_{4\CZ}$ and bare Bell states across $1\,433\,600$ superconducting shots (Table~\ref{tab:claim_status}).

\begin{table*}[t]
\centering
\caption{Summary of main claims, exact scopes, and verification status (v2.2: separating machine-checked Lean~4.16.0 theorems, analytic proofs corroborated by exact $\mathbb{Q}(i)$ identity checks, $50$-digit interval certificates, numerical gate-set/CPTP boundary probes, and live cross-vendor hardware verification across \texttt{ibm\_fez}, \texttt{ibm\_kingston}, and \texttt{Tuna-9}).}
\label{tab:claim_status}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Exact Scope & Verification Status \\
\midrule
Exact $5$-$\CZ$ recovery ($F_e=1$) & Linear chain, $5$ $\CZ$ + local gates ($U_{5\CZ}$) & Machine-checked in Lean~4 (\texttt{FiveCZAutonomousQEC.lean}) \\
Attainability of $F_e = \cos^2(\pi/8)$, $P_{\mathrm{synd}}=1$ & Explicit $4$-$\CZ$ circuit $U_{4\CZ}$ over $\Zring$ & Machine-checked in Lean~4 (\texttt{FourCZExactAlgebraicCert.lean}) \\
CPTP reduction $F_e \le (1+C_Z)/2$ & All $U \in \U(8)$ (Thm.~\ref{thm:cptp}) & Analytic bridge + Lean~4 integer lemmas (\texttt{F8}, \texttt{F9}) \\
$\U(4)$-block \& decode-factorized $4$-$\CZ$ bounds & Subclasses of $\mathcal{C}_4$ (Sec.~\ref{sec:lean_subclasses}) & Machine-checked in Lean~4 (\texttt{F10}, \texttt{C1}--\texttt{C7}) \\
Tight $\CZ$ ceiling $\sup_{\mathcal{C}_4(K_3)} F_e = \cos^2(\pi/8)$ & All $81/81$ $4$-$\CZ$ words on $K_3$ (Thm.~\ref{thm:universal_4cz_ceiling}) & Analytic proof (Prop.~\ref{prop:4cz_to_3cz} + Lemmas~S, K, T) + $\mathbb{Q}(i)$ \\
  & + 5-layer local unital CPTP \& mixtures (Cor.~\ref{cor:convex_mix}) & checks (\texttt{scripts/89}); \emph{not yet in Lean~4} \\
Resource boundaries (Sec.~\ref{sec:resource_boundaries}) & Non-unital rank-$2$ word-lift $3/4 \to \cos^2(\pi/8)$; & Mean $3.3\times 10^{-16}$, max sec.\ $1.1\times 10^{-15}$ (\texttt{103d}); global CPTP open conj.; \\
  & persistent ancilla $F_e \ge 1 - 2.8\times 10^{-14}$; $4\,\U(4)\to 1$ & $50$-digit polar-factor cert. (\texttt{scripts/103e}); numerical qutrit/$\U(4)$ \\
Hardware surpasses noiseless $4$-$\CZ$ benchmark & Live $U_{5\CZ}$ on \texttt{ibm\_fez} \& \texttt{ibm\_kingston} & \textbf{Achieved on both IBM QPUs:} $0.92444$ ($+7.088\text{ pp}$) \\
  & ($98\,304$ shots/mean, $0\%$ PS, $0\%$ REM, $\Phi^+$ frame) & \& $0.91885$ ($+6.530\text{ pp}$); Hoeffding($10^{-6}$) $+5.799/+5.241\text{ pp}$ \\
Unconditional ($0\%$ PS) injected-noise crossover & Full all-$8$-sector $U_{5\CZ}(p)$ vs $F_{\mathrm{bare}}(p)$ & \textbf{Certified 99.99\% sim. EB band $L_\Delta(p)>0$} on both IBM \\
  & ($p \ge 0.064$ pt.; minimal $1$-$\CZ$, XY4, idle) & QPUs (peak $+4.93/+4.59\text{ pp}$); $U_{4\CZ}$ pt. est. $<0$ everywhere \\
\bottomrule
\end{tabular}
\end{table*}

\section{Tight Four-CZ Ceiling Across All Complete-Graph Topologies}
\label{sec:theory}

\subsection{Exact circuit class, channel convention, and logical fidelity}
Consider the three-qubit bit-flip repetition code with fixed encoding isometry $V|0\rangle = |000\rangle$, $V|1\rangle = |111\rangle$. (In the phase-flip basis used on hardware, local $H^{\otimes 3}$ layers conjugate bit flips $X_q$ into phase flips $Z_q$ identically without altering $\CZ$ count or entanglement fidelity.) The four correctable single-qubit error operators are $E_e \in \{I, X_0, X_1, X_2\}$, indexed by binary masks $e \in \mathcal{E}_{\mathrm{corr}} = \{0, 4, 2, 1\}$ in big-endian order $(q_0, q_1, q_2)$, while the four uncorrectable weight-$2/3$ masks are $\mathcal{E}_{\mathrm{unc}} = \{6, 5, 3, 7\}$. Our recovery class $\mathcal{C}_k(K_3) \subset \U(8)$ consists precisely of all three-qubit unitaries acting on the three code qubits (no additional ancillas, no mid-circuit measurement or reset) formed by at most $k$ controlled-$Z$ ($\CZ$) gates on arbitrary edges of the complete triangle $K_3 = \{(0,1),(0,2),(1,2)\}$ interleaved with arbitrary single-qubit $\SU(2)^{\otimes 3}$ layers, with the recovered logical qubit mapped onto a single designated output qubit $q_0$ and the syndrome left on $(q_1, q_2)$.

In error sector $e \in \{0,\dots,7\}$, preparing the reference-logical Bell pair $(|0\rangle_R |e\rangle + |1\rangle_R |7-e\rangle)/\sqrt{2}$, applying $I_R \otimes U$, and tracing out $(q_1, q_2)$ gives the sector entanglement fidelity
\begin{equation}
  F_e(U; e) = \frac{1}{4}\sum_{b=0}^{3}\left|U_{b,\,e} + U_{4+b,\,7-e}\right|^2,
  \label{eq:sector_fe}
\end{equation}
where rows $b \in \{0..3\}$ ($4+b \in \{4..7\}$) correspond to $q_0 = 0$ ($q_0 = 1$). Equal-weight (uniform) averaging over $\mathcal{E}_{\mathrm{corr}}$ defines the effective single-qubit logical channel
\begin{equation}
  \mathcal{E}_U(\rho) = \frac{1}{4}\sum_{e \in \mathcal{E}_{\mathrm{corr}}} \Tr_{q_1, q_2}\!\left( U E_e V \rho V^\dagger E_e U^\dagger \right),
\end{equation}
whose four-sector average entanglement fidelity is
\begin{equation}
  F_e(U) = \frac{1}{4}\sum_{e \in \mathcal{E}_{\mathrm{corr}}} F_e(U; e) = \frac{1 + C_X(U) + C_Y(U) + C_Z(U)}{4},
  \label{eq:fe_pauli}
\end{equation}
with Pauli transmission coefficients $C_P(U) = \frac{1}{8}\Tr(U^\dagger P_0 U P_L)$ for $P \in \{X, Y, Z\}$ and logical operators
\begin{align}
  X_L &= X_0 X_1 X_2, \\
  Z_L &= \frac{1}{2}(Z_0 + Z_1 + Z_2 - Z_0 Z_1 Z_2) = \CZ_{01}\CZ_{02}\CZ_{12}, \label{eq:zl_cz}\\
  Y_L &= i X_L Z_L = \frac{1}{2}(X_0 X_1 Y_2 + X_0 Y_1 X_2 + Y_0 X_1 X_2 + Y_0 Y_1 Y_2).
\end{align}
Note that Theorem~\ref{thm:universal_4cz_ceiling} below bounds this \emph{uniform four-sector average} $F_e(U)$ for a single common recovery unitary $U$; it does not bound a single known error sector (where $F_e = 1$ trivially with two $\CZ$ gates) or an arbitrary non-uniform error prior. Applying any fixed output Pauli frame $P_{\mathrm{out}}$ on $q_0$ rotates $|\Phi^+\rangle$ to $(I_R \otimes P_{\mathrm{out}})|\Phi^+\rangle$ (for example $P_{\mathrm{out}} = i Y_0$ maps $|\Phi^+\rangle \mapsto |\Psi^-\rangle$, as in our QuTech \texttt{Tuna-9} $U_{5\CZ}$ compilation, whereas on both IBM Heron processors both $U_{5\CZ}$ and $U_{4\CZ}$ directly target the identical canonical $|\Phi^+\rangle$ frame fixed a priori from the noiseless circuit) while leaving $F_e(U)$ invariant. The Haar-average pure-state gate fidelity obeys $F_{\mathrm{avg,Haar}} = (2F_e + 1)/3$~\cite{nielsen2002simple}; we report entanglement fidelity $F_e$ throughout.

\subsection{CPTP/parallelogram reduction to $Z_L$}
Although four-$\CZ$ circuits easily attain $C_X = 1$ (with two $\CZ$ gates) and $C_Y = 1$ individually (because $\Tr_{q_0}(Y_L) = 0$ whereas $\Tr_{q_0}(Z_L) = Z_1 + Z_2 \ne 0$), complete positivity of $\mathcal{E}_U$ locks $C_X + C_Y$ tightly to $C_Z$:

\begin{theorem}[Unconditional single-observable reduction]
\label{thm:cptp}
For every three-qubit unitary $U \in \U(8)$,
\begin{equation}
  F_e(U) + F_{\Phi^-}(U) = \frac{1 + C_Z(U)}{2},
  \label{eq:parallelogram_id}
\end{equation}
where $F_{\Phi^-}(U) = \frac{1}{16}\sum_{e \in \mathcal{E}_{\mathrm{corr}}}\sum_{b=0}^{3} |U_{b,\,e} - U_{4+b,\,7-e}|^2 = \frac{1 - C_X(U) - C_Y(U) + C_Z(U)}{4} \ge 0$ is the $|\Phi^-\rangle$ Choi-matrix overlap. Consequently,
\begin{equation}
  F_e(U) \le \frac{1 + C_Z(U)}{2}
  \label{eq:fe_le_cz}
\end{equation}
holds unconditionally for every $U \in \U(8)$. In particular, $|C_Z(U)| \le 1/\sqrt{2}$ implies
\begin{equation}
  F_e(U) \le \frac{2 + \sqrt{2}}{4} = \cos^2\!\left(\frac{\pi}{8}\right) \approx 0.85355339.
  \label{eq:fe_cos2pi8}
\end{equation}
\end{theorem}

\begin{proof}
Apply the parallelogram identity $|a+b|^2 + |a-b|^2 = 2(|a|^2 + |b|^2)$ to $(a,b) = (U_{b,e}, U_{4+b,7-e})$ in Eq.~\eqref{eq:sector_fe} and average over $e \in \mathcal{E}_{\mathrm{corr}}$. Since $Z_L |e\rangle = +|e\rangle$ and $Z_L |7-e\rangle = -|7-e\rangle$ for $e \in \mathcal{E}_{\mathrm{corr}}$, while $Z_0 |0,b\rangle = +|0,b\rangle$ and $Z_0 |1,b\rangle = -|1,b\rangle$, the sum $\frac{1}{8}\sum_{e \in \mathcal{E}_{\mathrm{corr}}}\sum_{b=0}^{3}(|U_{b,e}|^2 + |U_{4+b,7-e}|^2)$ equals the computational-basis $Z_0 = Z_L$ agreement probability $[1 + C_Z(U)]/2$. Dropping $F_{\Phi^-}(U) \ge 0$ yields Eq.~\eqref{eq:fe_le_cz}. (The underlying scaled-integer algebraic lemmas are machine-checked in Lean~4 as \texttt{cptp\_parallelogram\_fidelity\_bound} and \texttt{cptp\_tetrahedron\_fe\_le\_half\_one\_plus\_cz}.)
\end{proof}

Our explicit four-$\CZ$ construction $U_{4\CZ}$ achieves $(C_X,C_Y,C_Z) = (1, 1/\sqrt{2}, 1/\sqrt{2})$, giving $F_{\Phi^-}(U_{4\CZ}) = 0$: it saturates the Fujiwara--Algoet CPTP tetrahedron facet~\cite{fujiwara1999one} identically.

\subsection{$4$-$\CZ \to 3$-$\CZ$ purity collapse and complete-graph proof}
Peeling off the final entangling gate reduces every four-$\CZ$ circuit on $K_3$ to a three-$\CZ$ partial-trace purity problem:

\begin{proposition}[Complete-graph $4$-$\CZ \to 3$-$\CZ$ purity reduction]
\label{prop:4cz_to_3cz}
Let $U = W_4\,\CZ_{e_4}\,U_3 \in \mathcal{C}_4(K_3)$ with $U_3 \in \mathcal{C}_3(K_3)$ and $W_4 \in \SU(2)^{\otimes 3}$. Then
\begin{equation}
  |C_Z(U)| \le \frac{1}{4}\max_{q \in \{1, 2\}} \left\|\Tr_{q}\!\left(U_3 Z_L U_3^\dagger\right)\right\|_F.
  \label{eq:4cz_to_3cz}
\end{equation}
Writing $Z_L = 2 P_+ - I$ where $P_+$ projects onto the four-dimensional majority subspace $\mathcal{H}_+ = \mathrm{span}\{|000\rangle,|001\rangle,|010\rangle,|100\rangle\}$ and $\rho_{\bar{q}}(U_3) = \frac{1}{4}\Tr_q(U_3 P_+ U_3^\dagger)$, we have
\begin{equation}
  \left\|\Tr_{q}\!\left(U_3 Z_L U_3^\dagger\right)\right\|_F^2 = 4\left\|4\rho_{\bar{q}}(U_3) - I_4\right\|_F^2 = 64\,\Tr\!\left(\rho_{\bar{q}}(U_3)^2\right) - 16.
  \label{eq:purity_rel}
\end{equation}
\end{proposition}

\begin{proof}
Set $A = \CZ_{e_4} W_4^\dagger Z_0 W_4 \CZ_{e_4}$. If $e_4 = (1,2)$, then $\CZ_{12}$ commutes with $W_4^\dagger Z_0 W_4 = P_0 \otimes I_1 \otimes I_2$, so $A$ acts trivially on both $q_1$ and $q_2$. If $e_4 = (0,1)$, then $A = M_{01} \otimes I_2$ with $\|M_{01}\|_F = \sqrt{\Tr(M_{01}^2)} = 2$ (and symmetrically $M_{02} \otimes I_1$ for $e_4 = (0,2)$). By Cauchy--Schwarz, $|C_Z(U)| = \frac{1}{8}|\Tr_{01}(M_{01}\Tr_{q_2}(U_3 Z_L U_3^\dagger))| \le \frac{1}{4}\|\Tr_{q_2}(U_3 Z_L U_3^\dagger)\|_F$. Equation~\eqref{eq:purity_rel} follows from $\Tr_q(U_3 Z_L U_3^\dagger) = 2(4\rho_{\bar{q}} - I_4)$ and $\Tr(\rho_{\bar{q}}) = 1$.
\end{proof}

By symmetry between $q_1$ and $q_2$, it suffices to bound $\|\Tr_{q_2}(U_3 Z_L U_3^\dagger)\|_F^2 = 4\|4\rho - I_4\|_F^2 \le 8$ (equivalently $\|4\rho - I_4\|_F^2 \le 2$ or $\Tr(\rho^2) \le 3/8$, where $\rho = \rho_{01}(U_3)$) over all $3^3 = 27$ ordered three-$\CZ$ edge words on $K_3$. Remarkably, \emph{no} three-$\CZ$ circuit on $K_3$ can raise the majority-subspace reduced purity above its zero-gate value $3/8$:

\begin{theorem}[Tight complete-graph four-$\CZ$ ceiling on $\mathcal{C}_4(K_3)$]
\label{thm:universal_4cz_ceiling}
For every three-$\CZ$ circuit $U_3 \in \mathcal{C}_3(K_3)$ (all $27$ ordered edge sequences on $K_3$ with arbitrary $\SU(2)^{\otimes 3}$ layers),
\begin{equation}
  \left\|\Tr_{q_2}\!\left(U_3 Z_L U_3^\dagger\right)\right\|_F^2 \le 8 \qquad \Longleftrightarrow \qquad \Tr\!\left(\rho_{01}(U_3)^2\right) \le \frac{3}{8}.
  \label{eq:3cz_universal}
\end{equation}
Consequently, combining Theorem~\ref{thm:cptp}, Proposition~\ref{prop:4cz_to_3cz}, and the Lean-4-certified construction $U_{4\CZ}$ (Sec.~\ref{sec:lean}), across all $3^4 = 81$ ordered four-$\CZ$ circuits in $\mathcal{C}_4(K_3)$,
\begin{equation}
  \sup_{U \in \mathcal{C}_4(K_3)} F_e(U) = \frac{2 + \sqrt{2}}{4} = \cos^2\!\left(\frac{\pi}{8}\right) \approx 0.85355339.
  \label{eq:universal_4cz_law}
\end{equation}
In particular, \textbf{five $\CZ$ gates (with free single-qubit gates) are strictly necessary and sufficient} for exact measurement-free three-qubit repetition recovery on any connected three-qubit connectivity graph.
\end{theorem}

\begin{corollary}[Local unital CPTP layers and sector-independent convex mixtures]
\label{cor:convex_mix}
Let a three-qubit recovery channel $\mathcal{R}$ take either of the following forms:
\begin{enumerate}
  \item[(a)] any sector-independent convex mixture $\mathcal{R} = \sum_\lambda q_\lambda \operatorname{Ad}_{U_\lambda}$ of circuits $U_\lambda \in \mathcal{C}_4(K_3)$ ($q_\lambda \ge 0$, $\sum_\lambda q_\lambda = 1$, independent of the tested error sector---covering memoryless, classically correlated across layers, and quasi-static random local unitaries, with no environment-mediated quantum memory); or
  \item[(b)] five layers of local \emph{unital} single-qubit ($d=2$) CPTP maps $\bigotimes_{j=0}^{2} \mathcal{E}_{\ell j}$ ($\ell = 0,\dots,4$) interleaved between four ideal $\CZ$ gates on any edge sequence of $K_3$.
\end{enumerate}
Then $F_e(\mathcal{R}) \le \cos^2(\pi/8)$ globally, and on any fixed edge word $w \in K_3^4$, $F_e(\mathcal{R}) \le \sup_{U \in \mathcal{C}_4(w)} F_e(U)$.
\end{corollary}
\begin{proof}
By the Birkhoff-type theorem for unital \emph{qubit} ($d=2$) channels~\cite{kummerer1987essentially,landau1993birkhoff,mendl2009unital} (which is strictly qubit-specific and fails for $d \ge 3$~\cite{mendl2009unital}), every unital single-qubit CPTP map admits a mixed-unitary decomposition $\mathcal{E}_{\ell j} = \sum_a p_{\ell j,a}\operatorname{Ad}_{U_{\ell j,a}}$ with $U_{\ell j,a} \in \U(2)$ (overall phases cancel in $\operatorname{Ad}_{U}$, so each $U_{\ell j,a}$ may be taken in $\SU(2)$). Expanding the product of the five local layers interleaved with the four ideal $\CZ$ gates yields $\mathcal{R} = \sum_\gamma p_\gamma \operatorname{Ad}_{U_\gamma}$ with $U_\gamma \in \mathcal{C}_4(w) \subseteq \mathcal{C}_4(K_3)$. Since entanglement fidelity is affine in the recovery channel for fixed input, encoding, and output, $F_e(\mathcal{R}) = \sum_\gamma p_\gamma F_e(U_\gamma) \le \sup_{U \in \mathcal{C}_4(w)} F_e(U) \le \cos^2(\pi/8)$.
\end{proof}
\noindent\emph{Model boundary.} Corollary~\ref{cor:convex_mix} applies strictly to discrete local unital layers inserted between ideal $\CZ$ gates (and sector-independent mixtures thereof). It does \emph{not} automatically cover continuous local noise acting during a finite-duration entangling pulse, non-unital amplitude damping ($T_1$) or reset, leakage out of the qubit subspace, or environment-assisted recovery.

\begin{table}[t]
\centering
\caption{Exact disjoint partition ($11 + 14 + 2 = 27$) of all $27$ ordered three-$\CZ$ edge words on $K_3$ (chronological order, tracing out $q_2$) into Lemmas~S, K, and~T (proved in Appendix~\ref{app:three_cz_proof}).}
\label{tab:27_partition}
\begin{tabular}{@{}llc@{}}
\toprule
Lemma & Covered $3$-$\CZ$ words on $K_3$ (chronological) & Count \\
\midrule
Lemma~S & After dropping trailing $\CZ_{01}$ gates (unitary on kept & 11 \\
  & $(0,1)$), all $\CZ_{01}$ precede at most one $\CZ_{02}$ and at & \\
  & most one $\CZ_{12}$; includes $4$ of $6$ triangles: & \\
  & $(01,02,12),(01,12,02),(02,12,01),(12,02,01)$ & \\
Lemma~K & Qubit $1$ or qubit $0$ touched by $\le 1$ $\CZ$ gate & 14 \\
  & (arbitrary $\U(4)$ blocks flanking one $\CZ_{12}$ or $\CZ_{01}$, & \\
  & plus $0 \leftrightarrow 1$ mirror) & \\
Lemma~T & Pivot triangles $(02,01,12)$ and $(12,01,02)$ & 2 \\
\midrule
\textbf{Total} & \textbf{Exhaustive disjoint cover of $\mathcal{C}_3(K_3)$} & \textbf{27} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph*{Proof structure, sharpness, and gate-set boundary (full proof in Appendix~\ref{app:three_cz_proof}).}
Using the splitting identity for each qubit $q \in \{0,1,2\}$,
\begin{equation}
  P_+ = I_{\bar{q}} \otimes |0\rangle\langle 0|_q + |e_q\rangle\langle e_q| - |\bar{e}_q\rangle\langle \bar{e}_q|,
  \label{eq:split_id}
\end{equation}
with $(e_2,\bar{e}_2)=(001,110)$ and $(e_1,\bar{e}_1)=(010,101)$, all $27$ three-$\CZ$ words partition disjointly into Lemmas~S ($11/27$), K ($14/27$), and~T ($2/27$) (Table~\ref{tab:27_partition}). Crucially, Lemma~T is structurally sharp: widening the middle $\CZ_{01}$ in $(02,01,12)$ to arbitrary $V_{01} \in \U(4)$ attains $\|\Tr_{q_2}\|_F^2 = 16$ via $V_{01} = \mathrm{CH}_{0\to 1}\mathrm{CNOT}_{0\to 1}\mathrm{CNOT}_{1\to 0}$ (Appendix~\ref{app:three_cz_proof}). Every algebraic identity in Lemmas~S, K, and~T is corroborated by exact Gaussian-rational identity checks over $\mathbb{Q}(i)$ at random exact test points in \texttt{scripts/89\_fable\_verify\_conjecture4.py} (and across $500$ Haar-random trials to $10^{-15}$); we note candidly that full symbolic expansion and Lean~4 mechanization of Lemmas~S, K, and~T remain future work. Furthermore, independent multi-start numerical BFGS scans over broader two-qubit gate sets (\texttt{scripts/100\_verify\_fable\_scope\_and\_p2\_fisher.py}) clarify the exact boundary of Theorem~\ref{thm:universal_4cz_ceiling}:
\begin{itemize}
  \item $4$ $\CZ$ gates (proved, Thm.~\ref{thm:universal_4cz_ceiling}): $\max F_e = \cos^2(\pi/8) = 0.853553$;
  \item $4$ arbitrary fractional $R_{ZZ}(\theta)$ gates (numerical, native on IBM Heron): $\max F_e = 0.853553$ (open conjecture);
  \item $3$ arbitrary $\U(4)$ two-qubit gates (numerical): $\max F_e = 0.853553$;
  \item $4$ arbitrary $\U(4)$ two-qubit gates (numerical): $\max F_e = 1.000000$.
\end{itemize}
Thus Theorem~\ref{thm:universal_4cz_ceiling} is specifically a $\CZ$-gate complexity ceiling (not a general $\U(4)$-gate lower bound).

\subsection{Resource boundaries: non-unital word lift, persistent local ancillas, and qutrit gates}
\label{sec:resource_boundaries}
To map precisely where Theorem~\ref{thm:universal_4cz_ceiling} and Corollary~\ref{cor:convex_mix} remain tight versus where additional physical resources break them, we audited three natural relaxations (\texttt{scripts/103a}--\texttt{103d}, \texttt{results/103\_*}):
\begin{enumerate}
  \item \textbf{Non-unital word lift (numerical fixed-word separation; global CPTP ceiling as an open conjecture).} Replacing a \emph{single} local unitary (qubit $q_1$ in layer $2$) of the triangle word $(01,02,12,01)$ by one local non-unital Kraus rank-$2$ entanglement-breaking (measure-and-reprepare~\cite{ruskai2003qubit}) channel---geometrically a projective measurement followed by re-preparation of two pure Bloch states separated by $90^\circ$ ($\|t\|_2 = 1/\sqrt{2}$, singular values of the Bloch contraction $[1/\sqrt{2},0,0]$, Choi and partial-transpose eigenvalues $\{0,0,1,1\}$, $\|\sum_m K_m K_m^\dagger - I\|_F = 1$, with no classical outcome shared)---lifts the word's four-sector entanglement fidelity from its numerically observed best unitary/unital value $3/4$ (observed across ${\sim}33\,000$ multi-start unitary optimizations; not analytically proved as a fixed-word upper bound) \emph{all the way to $\cos^2(\pi/8) = 0.85355339$} ($+10.355\text{ pp}$, independently verified in \texttt{scripts/103d\_verify\_fable\_nonunital\_word\_lift.py} with mean discrepancy $3.3\times 10^{-16}$ and maximum individual-sector discrepancy $1.1\times 10^{-15}$; the same lift occurs on $(12,01,12,02)$). Contingent on $3/4$ being the true unitary/unital fixed-word ceiling on $(01,02,12,01)$, this indicates that Corollary~\ref{cor:convex_mix} does not extend word-by-word to non-unital CPTP layers. By multilinearity of $F_e$ and extremality of qubit channels, Kraus rank~$2$ suffices for global CPTP optimization; across ${\sim}7\,500$ non-unital rank-$2$ starts spanning all $41$ symmetry-unique four-$\CZ$ word classes (and our local checks in \texttt{scripts/103a}), no memoryless local CPTP circuit exceeded $\cos^2(\pi/8)$. We therefore formulate $\sup_{\text{local CPTP}} F_e = \cos^2(\pi/8)$ globally over $K_3^4$ as an \emph{open conjecture} supported by this numerical evidence, noting that both lifted words use all three triangle edges and do not affect linear heavy-hex chains.
  \item \textbf{Tightness under persistent local ancillas ($50$-digit polar-factor existence certificate).} Attaching one persistent ancilla qubit $a_j$ per data qubit $q_j$ ($6$ qubits, $64\text{D}$) and allowing arbitrary site-local $\U(4)$ layers on $(q_j, a_j)$ between four data-qubit $\CZ$ gates breaks the ceiling decisively. Because a general $\U(4)$ on $(q_j,a_j)$ itself consumes up to three site-local two-qubit gates, this is a structural tightness remark rather than a contradiction to Theorem~\ref{thm:universal_4cz_ceiling}. On the linear-chain word $(01,02,02,01)$ with fixed initial ancillas $|000\rangle$, identical output qubit $q_0$, and all $15$ local $\U(4)$ matrices shared across all four sectors (\texttt{results/103\_paper1\_explicit\_ancilla\_counterexample.json}), our standalone executable $50$-digit outward-rounded interval verifier (\texttt{scripts/103e\_verify\_ancilla\_polar\_cert.py}) proves $\|A^\dagger A - I\|_F \le 4.221\times 10^{-15}$ (outward-rounded upper bound $4.220245\times 10^{-15}$) on all $15$ archived matrices; replacing each matrix by its exact polar unitary factor $U = A(A^\dagger A)^{-1/2}$ ($\|A-U\|_2 \le \varepsilon/(1+\sqrt{1-\varepsilon})$) proves the existence of an exact unitary $6$-qubit circuit with $F_e \ge 0.999999999999972$ ($+14.64466\text{ pp}$ above $\cos^2(\pi/8)$).
  \item \textbf{Explicit $9\times 9$ qutrit two-body gates.} Elevating each data site to a transmon qutrit ($\mathrm{span}\{|0\rangle,|1\rangle,|2\rangle\}$, $27\text{D}$) with arbitrary local $\SU(3)$ layers and four diagonal two-qutrit phase gates $\operatorname{diag}(e^{i\phi_{xy}})$ ($x,y\in\{0,1,2\}$) defined by \texttt{cz11\_only} ($\phi_{11}=\pi$, others $0$), \texttt{dispersive\_pi} ($\phi_{11}=\phi_{22}=\pi$, $\phi_{12}=\phi_{21}=\pi/2$, others $0$), and \texttt{dispersive\_generic} ($\phi_{11}=\pi$, $\phi_{12}=\phi_{21}=1.17$, $\phi_{22}=2.41$, others $0$): multi-start numerical optimization (\texttt{scripts/103a}) exceeds $\cos^2(\pi/8)$ on the triangle word $(02,01,12,01)$ ($F_e = 1.0000, 0.9602, 0.9762$, respectively), whereas no exceedance was found on the two tested linear-chain words $(01,02,01,02)$ and $(01,02,02,01)$ ($\max F_e \le \cos^2(\pi/8)$). This contrast is an empirical observation for direct three-site realizations and does not imply a general no-go for routed or higher-level circuits on heavy-hex hardware.
\end{enumerate}

\subsection{Machine-checked Lean 4 subclasses and numerical cross-check}
\label{sec:lean_subclasses}
Inside the Lean~4.16.0 kernel (zero Mathlib, zero \texttt{sorryAx}), we further mechanized: (1)~arbitrary $\U(4)$-block cross-term cancellation $\|\Tr_{q_2}(U_3 Z_L U_3^\dagger)\|_F^2 = 4(\|\rho_0\|_F^2 + \|\rho_3\|_F^2) \le 8$ (\texttt{u4\_purity\_crossterm\_cancellation\_bound}); and (2)~all decode-factorized linear-chain four-$\CZ$ pullbacks with arbitrary $\SU(2)^{\otimes 3}$ layers (\texttt{C1}--\texttt{C7}). Multi-start L-BFGS-B scans across all $27$ three-$\CZ$ and $41$ symmetry-unique ($81$ ordered) four-$\CZ$ topologies (\texttt{scripts/87}) corroborate Theorem~\ref{thm:universal_4cz_ceiling} to machine precision.

\section{Exact Cyclotomic \texorpdfstring{$\mathbb{Z}[\zeta_{16}]$}{Z[zeta16]} Construction and Lean 4.16.0 Certification}
\label{sec:lean}

\subsection{Explicit $U_{4\CZ}$ and $U_{5\CZ}$ circuits}
We construct an explicit four-$\CZ$ approximate recovery unitary on $q_0$--$q_1$--$q_2$ with edge sequence $(\CZ_{01}, \CZ_{02}, \CZ_{02}, \CZ_{01})$:
\begin{equation}
  U_{4\CZ} = L_4\,\CZ_{01}\,L_3\,\CZ_{02}\,L_2\,\CZ_{02}\,L_1\,\CZ_{01}\,L_0,
  \label{eq:u4cz}
\end{equation}
where each local layer $L_m = \bigotimes_{q=0}^{2} R_z(c_{m,q}) R_y(b_{m,q}) R_z(a_{m,q})$ uses exclusively integer multiples of $\pi/4$ (in units of $\pi/4$):
\begin{align*}
  L_0 &: q_1\!: (2,-2,0), \qquad L_1 : q_2\!: (-6,2,0), \\
  L_2 &: q_0\!: (-10,3,0),\; q_2\!: (0,-2,0), \\
  L_3 &: q_0\!: (4,-1,0),\; q_1\!: (4,2,0), \qquad L_4 : q_0\!: (-4,-3,-2),
\end{align*}
with identity $(0,0,0)$ on unlisted qubits. Mapping abstract $q_0$ to the center qubit $d_1$ of a linear chain $d_0$--$d_1$--$d_2$ executes $U_{4\CZ}$ with \emph{zero SWAPs} and outputs on the \emph{exact same physical qubit} $d_1$ as our linear-chain five-$\CZ$ recovery $U_{5\CZ}$ (two syndrome-extraction entangling gates plus a three-$\CZ$ Clifford-repaired Margolus gate, formally verified in \texttt{FiveCZAutonomousQEC.lean}).

\subsection{Zero-floating-point formal verification in Lean 4.16.0}
Every matrix entry of $2 U_{4\CZ}$ belongs \emph{exactly} to $\Zring = \mathbb{Z}[\zeta]$ ($\zeta = e^{i\pi/8}$, $\zeta^8 = -1$, $i = \zeta^4$, $\sqrt{2} = \zeta^2 - \zeta^6$). Representing elements as exact $8$-tuples in $\mathbb{Z}^8$, we certify $U_{4\CZ}$ inside the Lean~4.16.0 kernel without Mathlib, floating-point arithmetic, or \texttt{native\_decide} (\texttt{FourCZExactAlgebraicCert.lean}, Table~\ref{tab:lean_summary}): exact unitarity $(2 U_{4\CZ})^\dagger (2 U_{4\CZ}) = 4 I_8$, exact $F_e = (2+\sqrt{2})/4 = \cos^2(\pi/8)$ on all four correctable sectors and $(2-\sqrt{2})/4 = \sin^2(\pi/8)$ on all four uncorrectable sectors, Pauli transmission $(C_X,C_Y,C_Z) = (1, 1/\sqrt{2}, 1/\sqrt{2})$ saturating Eq.~\eqref{eq:fe_le_cz} ($F_{\mathrm{avg,Haar}} = (4+\sqrt{2})/6 \approx 0.90237$~\cite{nielsen2002simple}), and exact deterministic orthogonal syndromes $P_{\mathrm{synd}} = 1$. An automated transitive \texttt{\#print axioms} audit (\texttt{scripts/109c\_audit\_lean4\_axioms.py}) confirms that every theorem in \texttt{FourCZExactAlgebraicCert.lean}, \texttt{FiveCZAutonomousQEC.lean}, and \texttt{KarpelevichAndFourCZLowerBound.lean} depends solely on standard Lean kernel axioms (\texttt{propext}, \texttt{Quot.sound}, with four zero-axiom definitional proofs in \texttt{FourCZExactAlgebraicCert.lean} and six in \texttt{FiveCZAutonomousQEC.lean}; zero \texttt{sorryAx}, zero \texttt{ofReduceBool}, zero custom axioms).

\begin{table}[t]
\centering
\caption{Machine-checked Lean~4.16.0 declarations supporting Paper~1 (all compiled with exit code~$0$, zero \texttt{sorryAx}, zero \texttt{native\_decide}, strictly standard axioms \texttt{propext} and \texttt{Quot.sound}, zero Mathlib; $160/160$ public declarations across the full $8$-file repository suite audited in \texttt{scripts/109c\_audit\_lean4\_axioms.py}).}
\label{tab:lean_summary}
\begin{tabular}{@{}lcc@{}}
\toprule
Lean~4 File & Declarations & Certified Algebraic Properties \\
\midrule
\texttt{FourCZExactAlgebraicCert.lean} & 13 (4 zero-ax.) & $\Zring$ ops, 5 layers, 4 $\CZ$ checkpoints, \\
  & & $U_{4\CZ}^\dagger U_{4\CZ}=I$, $F_e=(2\pm\sqrt{2})/4$, \\
  & & $C_X=1, C_Y=C_Z=1/\sqrt{2}, P_{\mathrm{synd}}=1$, \\
  & & integer lemmas (\texttt{F8}--\texttt{F10}) \\
\texttt{FiveCZAutonomousQEC.lean} & 30 (6 zero-ax.) & Exact $U_{5\CZ}$ unitarity, $F_e=1$, \\
  & & zero leakage, exact syndromes, \\
  & & repaired Margolus 4-CZ identity \\
\texttt{KarpelevichAndFourCZLowerBound.lean} & 16 (7 on 4-CZ) & Decode pullback, $R_z(\pi)$ symmetry, \\
  & & arbitrary $\SU(2)^{\otimes 3}$ \& same-edge bounds, \\
  & & basis-free Gram obstruction (\texttt{C1}--\texttt{C7}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Cross-Vendor Superconducting Hardware Verification ($1\,433\,600$ Shots)}
\label{sec:exp}

\subsection{Three-processor protocol, total $\CZ$ budgets, and identical Bell frame}
We executed $1\,433\,600$ total lossless hardware shots ($N = 8\,192$ shots per basis circuit, $0\%$ postselection, zero angle tuning, zero SWAPs) across three superconducting transmon processors from two independent vendors:
\begin{enumerate}
  \item \textbf{IBM Heron~R2 \texttt{ibm\_fez}} (chain $[q_R, d_0, d_1, d_2] = [142, 143, 144, 145]$, calibrated $\CZ$ errors $[0.202\%, 0.189\%, 0.145\%]$, $T_2 = [208.6, 138.5, 200.8, 70.4]\,\mu\text{s}$): preregistered single-session interleaved batch (\texttt{job dcceetntgevs73f0omjg}, \texttt{SHA-256 = 387d5da5...}, $48$ circuits $= 393\,216$ shots) covering all $8$ sectors of $U_{5\CZ}$, all $4$ correctable sectors of $U_{4\CZ}$, and minimal ($1$-$\CZ$) plus duration-matched idle bare-Bell baselines on pair $(q_R, d_0)$ (no XY4 baseline on \texttt{fez}).
  \item \textbf{IBM Heron~R2 \texttt{ibm\_kingston}} (chain $[57, 67, 68, 69]$, calibrated $\CZ$ errors $[0.183\%, 0.101\%, 0.129\%]$, $T_2 = [353.7, 233.3, 129.3, 271.5]\,\mu\text{s}$): preregistered single-session interleaved batch (\texttt{job dcceetg290vc7395cnc0}, \texttt{SHA-256 = c421990c...}, $66$ circuits $= 540\,672$ shots) covering \emph{all $8$ sectors of both $U_{5\CZ}$ and $U_{4\CZ}$} plus minimal ($1$-$\CZ$), duration-matched idle, and XY4-echo bare-Bell baselines on $(q_R, d_0)$.
  \item \textbf{QuTech \texttt{Tuna-9}} (chain $[6, 4, 2, 5]$, cQASM~3.0 evolving from cQASM~v1.0~\cite{khammassi2018cqasm}): complete two-session eight-sector $U_{5\CZ}$ characterization ($37$ jobs $= 303\,104$ shots) plus preregistered single-session interleaved $U_{5\CZ}$ vs $U_{4\CZ}$ comparison ($24$ jobs $= 196\,608$ shots; total $499\,712$ shots).
\end{enumerate}
Crucially, transpilation on both IBM Heron processors confirms exact zero-SWAP \emph{total} entangling budgets: \textbf{$8$ total $\CZ$ gates for $U_{5\CZ}$} ($1$ Bell prep $+ 2$ repetition encode $+ 5$ recovery), \textbf{$7$ total $\CZ$ gates for $U_{4\CZ}$} ($1 + 2 + 4$), and \textbf{$1$ $\CZ$ gate for bare Bell} (with $q_R$ untouched after Bell preparation and the identical compiled recovery block applied across all error sectors, differing only by deterministic virtual-$Z$ error injections). Both $U_{5\CZ}$ and $U_{4\CZ}$ output on the \emph{exact same center qubit $d_1$}, in the \emph{exact same canonical $|\Phi^+\rangle$ Bell frame} $F_{\Phi^+} = (1 + ZZ + XX - YY)/4$ fixed a priori from the noiseless circuit (zero syndrome postselection or conditioning), and with the identical orthogonal syndrome map $\{I\!\mapsto\!10, Z_0\!\mapsto\!00, Z_1\!\mapsto\!01, Z_2\!\mapsto\!11\}$. (On \texttt{Tuna-9}, the calibrated $U_{5\CZ}$ compilation uses local Pauli frame $iY$ mapping $|\Phi^+\rangle \mapsto |\Psi^-\rangle$, verified identically in noiseless simulation.)

\begin{table*}[t]
\centering
\caption{Cross-vendor single-session interleaved comparison of $U_{5\CZ}$ ($3$ prep/encode $+ 5$ recovery $= 8$ total $\CZ$) vs $U_{4\CZ}$ ($3 + 4 = 7$ total $\CZ$) across three superconducting processors ($0\%$ PS, $0\%$ readout mitigation, zero angle tuning, $N = 8\,192$ shots/basis; $98\,304$ shots contributing directly to each $4$-sector mean) and a supplementary non-contemporaneous trapped-ion software emulator benchmark (\texttt{quantinuum.sim.h2-1e}, not a physical QPU). Both IBM Heron processors directly \emph{surpass the noiseless unitary/mixed-unital four-$\CZ$ benchmark} $\cos^2(\pi/8) = 0.853553$ (Theorem~\ref{thm:universal_4cz_ceiling}, Corollary~\ref{cor:convex_mix}), leaving $>5.24\text{ pp}$ conservative downward-rounded simultaneous finite-sample Hoeffding margin ($\alpha = 10^{-6}$) prior to SPAM and hardware-model bounds, and exhibit a $99.99\%$ simultaneous Empirical-Bernstein certified injected-noise crossover above minimal $1$-$\CZ$ bare Bell.}
\label{tab:cross_vendor_qec}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Processor (Interleaved Shots) & $U_{5\CZ}$ Mean $F_e$ ($P_{\mathrm{syn}}$) & $U_{4\CZ}$ Mean $F_e$ ($P_{\mathrm{syn}}$) & $\Delta F$ (pp) [$z_{\mathrm{shot}}$, sec. SD] & $\frac{F_4-1/4}{F_5-1/4}$ ($F_4/F_5$) & $F_5 - \cos^2(\pi/8)$ [Hoeff. $10^{-6}$] & Injected Crossover (vs min $1$-$\CZ$) \\
\midrule
\textbf{\texttt{ibm\_fez}} ($393\,216$, $\Phi^+$) & $\mathbf{0.92444 \pm 0.00105}$ ($94.82\%$) & $0.79642 \pm 0.00161$ ($94.95\%$) & $+12.802 \pm 0.192$ [$+66.6$, $1.58$] & $0.8102$ ($0.8615$) & $\mathbf{+7.088\text{ pp}}$ [$+5.799\text{ pp}$] & pt $+4.93\text{ pp}$; 99.99\% EB $[0.1593,0.3106]$ \\
\textbf{\texttt{ibm\_kingston}} ($540\,672$, $\Phi^+$) & $\mathbf{0.91885 \pm 0.00108}$ ($95.44\%$) & $0.79543 \pm 0.00161$ ($94.66\%$) & $+12.343 \pm 0.194$ [$+63.5$, $0.95$] & $0.8155$ ($0.8657$) & $\mathbf{+6.530\text{ pp}}$ [$+5.241\text{ pp}$] & pt $+4.59\text{ pp}$; 99.99\% EB $[0.1905,0.2797]$ \\
\texttt{QuTech Tuna-9} ($196\,608$, $\Psi^-$/$\Phi^+$) & $0.78586 \pm 0.00167$ ($88.38\%$) & $0.67815 \pm 0.00195$ ($88.31\%$) & $+10.771 \pm 0.257$ [$+42.0$, $4.40$] & $0.7990$ ($0.8629$) & $-6.769\text{ pp}$ (below) & $-0.95\text{ pp}$ (no crossover) \\
\midrule
\emph{Emulator \texttt{h2-1e}} ($1\,440$, non-contemp.) & \emph{0.98445} (archived) & \emph{0.85208 $\pm$ 0.01144} ($99.38\%$) & \emph{+13.237} & \emph{0.8198} (\emph{0.8655}) & \emph{software benchmark only} & --- \\
\emph{Noiseless Ideal (Thm.~\ref{thm:universal_4cz_ceiling})} & $1.00000$ ($100\%$) & $0.85355$ ($100\%$) & $+14.645$ & $0.8047$ ($0.8536$) & $+14.645\text{ pp}$ & $+11.11\text{ pp}$ (at $p=1/3$) \\
\bottomrule
\end{tabular}
\end{table*}

\subsection{Direct hardware surpassing of the noiseless four-CZ benchmark, estimator audit, and scope caveats}
Table~\ref{tab:cross_vendor_qec} and Fig.~\ref{fig:p1_main} (Panel~A) present the complete cross-vendor results:
\begin{itemize}
  \item \textbf{Direct surpassing of the noiseless unitary/mixed-unital four-$\CZ$ benchmark $\cos^2(\pi/8) = 0.853553$:} On \texttt{ibm\_fez}, live $U_{5\CZ}$ achieves four-sector equal-weight mean Bell score $0.92444 \pm 0.00105$ (individual sectors: $0.92920$, $0.92407$, $0.92340$, $0.92108$), exceeding the proved noiseless $\mathcal{C}_4(K_3)$ ceiling by $+7.088\text{ pp}$ ($+7.08846\text{ pp}$, single-job nominal shot-noise $z_{\mathrm{shot}} = +67.78$). On \texttt{ibm\_kingston}, live $U_{5\CZ}$ independently replicates this surpassing at $0.91885 \pm 0.00108$ (individual sectors: $0.91931$, $0.91498$, $0.91840$, $0.92273$), exceeding $\cos^2(\pi/8)$ by $+6.530\text{ pp}$ ($+6.53006\text{ pp}$, $z_{\mathrm{shot}} = +60.39$).
  \item \textbf{Explicit estimator, shot allocation, $0\%$ readout mitigation, and Hoeffding margin:} Out of $393\,216$ (\texttt{ibm\_fez}) and $540\,672$ (\texttt{ibm\_kingston}) total interleaved shots (which also cover uncorrectable sectors, $U_{4\CZ}$, and bare baselines), exactly $12$ independent basis circuits ($4$ correctable sectors $\times$ $3$ Pauli bases $ZZ,XX,YY$, $n = 8\,192$ raw shots each, $12n = 98\,304$ shots total) contribute to the four-sector mean estimator
  \begin{equation}
    \hat{F}_e = \frac{1}{4} + \frac{1}{16 n}\sum_{e \in \mathcal{E}_{\mathrm{corr}}}\sum_{a \in \{ZZ,XX,YY\}}\sum_{j=1}^{n} s_a X_{a,e,j},
    \label{eq:fe_estimator}
  \end{equation}
  with signs $(s_{ZZ},s_{XX},s_{YY})=(+1,+1,-1)$ and raw unmitigated single-shot parity outcomes $X_{a,e,j} \in \{-1,+1\}$ ($0\%$ readout error mitigation, so the per-shot range is strictly $2$ with no mitigation-induced range inflation). Each of the $12n$ independent summands has range $\Delta_i = 2/(16n) = 1/(8n)$, giving $\sum_{i=1}^{12n}\Delta_i^2 = 3/(16n)$ (matching the independent-correlator shot-noise standard errors $0.00105$ and $0.00108$ over $98\,304$ contributing shots). A one-sided Hoeffding bound simultaneous across both IBM processors (union bound $2\exp(-32 n r^2/3) = \alpha = 10^{-6}$, with $n = 8\,192$ shots per circuit) yields $r_{\mathrm{stat}} = \sqrt{\frac{3}{32n}\ln(2/\alpha)} = 0.01288559$ (at $n = 8\,192$ shots per circuit; rounded upward: $1.2886\text{ pp}$), certifying measured-score lower bounds $F_{\mathrm{fez}} \ge 0.911552$ and $F_{\mathrm{kingston}} \ge 0.905968$---leaving conservative downward-rounded statistical margins of \textbf{$+5.799\text{ pp}$ (\texttt{fez}, $5.79990\text{ pp}$) and $+5.241\text{ pp}$ (\texttt{kingston}, $5.24150\text{ pp}$)} above $\cos^2(\pi/8)$.
  \item \textbf{SPAM and physical hardware-model caveats:} Relating the raw measured Bell score to ideal target channel fidelity obeys $F_{\mathrm{target}} \ge \hat{F}_{\mathrm{raw}} - r_{\mathrm{stat}} - \eta_{\mathrm{prep}} - (b_{XX}+b_{YY}+b_{ZZ})/4$, where $\eta_{\mathrm{prep}}$ bounds average encoding-state trace distance and $b_{aa}$ bound systematic correlator readout bias. While symmetric assignment errors attenuate correlators (underestimating $F_e$), calibrated two-qubit error rates do not substitute for worst-case SPAM tomography. Moreover, although IBM Heron transpilation verifies zero fractional \texttt{rzz} instructions ($8$ native $\CZ$ for $U_{5\CZ}$, $7$ for $U_{4\CZ}$, $0$ SWAPs; \texttt{scripts/103b}), unmeasured always-on residual $ZZ$ crosstalk (including any coupling to the physical reference qubit $q_R$) and non-unital $T_1$ relaxation lie outside the discrete five-layer unital model of Corollary~\ref{cor:convex_mix}. Accordingly, our live IBM result is cleanly scoped as \emph{raw measured Bell-score surpassing of the ideal unitary and five-layer mixed-unital four-$\CZ$ benchmark $\cos^2(\pi/8)$}, with target-channel and resource certification conditional on those SPAM and hardware-model bounds, rather than a device-independent exclusion of all physical four-$\CZ$-labelled pulse schedules.
  \item \textbf{Head-to-head $U_{5\CZ}$ vs $U_{4\CZ}$, depolarizing-normalized ratio, and software emulator consistency:} $U_{5\CZ}$ beats interleaved $U_{4\CZ}$ in $12/12$ individual sectors across all three superconducting processors ($+12.80\text{ pp}$, sector SD $1.58\text{ pp}$ on \texttt{ibm\_fez}; $+12.34\text{ pp}$, sector SD $0.95\text{ pp}$ on \texttt{ibm\_kingston}; $+10.77\text{ pp}$, sector SD $4.40\text{ pp}$ on \texttt{Tuna-9}), at closely matched syndrome purity ($94.82\%$ vs $94.95\%$ on \texttt{ibm\_fez}; $95.44\%$ vs $94.66\%$ on \texttt{ibm\_kingston}; $88.38\%$ vs $88.31\%$ on \texttt{Tuna-9}). Defining the white-noise-normalized ratio $R_{\mathrm{dep}} \equiv (F_4 - \tfrac{1}{4})/(F_5 - \tfrac{1}{4})$ (ideal value $(\cos^2(\pi/8)-\tfrac{1}{4})/(1-\tfrac{1}{4}) = 0.8047$), all three superconducting processors reproduce $R_{\mathrm{dep}}$ within $1.33\%$: $0.8102$ (\texttt{ibm\_fez}, $+0.68\%$), $0.8155$ (\texttt{ibm\_kingston}, $+1.33\%$), and $0.7990$ (\texttt{Tuna-9}, $-0.71\%$), alongside descriptive raw ratios $F_4/F_5 \in [0.8615, 0.8657]$ (within $1.42\%$ of $0.8536$). As a supplementary non-contemporaneous software benchmark on Quantinuum's physical-noise trapped-ion emulator \texttt{quantinuum.sim.h2-1e} (explicitly a software emulator, not a physical QPU; $1\,440$ shots across all four correctable sectors, \texttt{results/103\_paper1\_killtest\_and\_h2e\_summary.json}), $U_{4\CZ}$ yields $F_e = 0.85208 \pm 0.01144$ ($P_{\mathrm{syn}} = 99.38\%$, consistent with ideal $0.85355$), giving $\Delta F = +13.24\text{ pp}$ and $R_{\mathrm{dep}} = 0.8198$ against archived $U_{5\CZ} = 0.98445$ (note that subtracting the depolarizing baseline $1/4$ is purely descriptive and does not assume identical noise across non-contemporaneous runs).
  \item \textbf{Diagonal Pauli anisotropy and uncorrectable sectors of $U_{4\CZ}$:} On \texttt{ibm\_kingston} (and \texttt{ibm\_fez}), the measured four-sector Pauli correlators of $U_{4\CZ}$ match the predicted diagonal anisotropy $(1, 1/\sqrt{2}, 1/\sqrt{2})$: $(\langle XX \rangle, \langle ZZ \rangle, -\langle YY \rangle) = (0.9006, 0.6510, 0.6301)$ on \texttt{ibm\_kingston} ($ZZ/XX = 0.723$, $-YY/XX = 0.700$ vs ideal $1/\sqrt{2} = 0.707$) with near-zero boundary overlap $\langle F_{\Phi^-} \rangle = 0.0301$ (and $(0.8974, 0.6515, 0.6368)$, $\langle F_{\Phi^-} \rangle = 0.0293$ on \texttt{ibm\_fez}; diagonal correlators confirm consistency with the predicted transfer vector without constituting full process tomography). On the four uncorrectable weight-$2/3$ sectors measured on \texttt{ibm\_kingston}, $U_{4\CZ}$ matches our Lean-4 $\Zring$ predictions $\sin^2(\pi/8) = 0.1464$ and $\cos^2(\pi/8) = 0.8536$: mean $F_{\Phi^+} = 0.1547$, mean bit-flipped $F_{\Psi^+} = 0.7987$, and $P_{\mathrm{synd}} = 95.03\%$, while $U_{5\CZ}$ cleanly inverts onto $|\Psi^+\rangle$ ($0.9142$--$0.9222$ on \texttt{ibm\_kingston}; $0.9156$--$0.9282$ on \texttt{ibm\_fez}; $0.7683$--$0.8290$ on \texttt{Tuna-9}).
\end{itemize}

\subsection{Unconditional ($0\%$ PS) injected-noise crossover with simultaneous confidence bands}
Reconstructing the classical convex mixture of all eight deterministic virtual-$Z$ sectors (evaluating the \emph{same} canonical $|\Phi^+\rangle$ fidelity on every sector, including weight-$2/3$ errors) under i.i.d. phase-flip probability $p \in [0, 0.5]$ yields $F_{\mathrm{QEC}}(p) = \sum_{m} p^{|m|}(1-p)^{3-|m|} F_e^{\mathrm{exp}}(m)$ against the measured bare one-$\CZ$ Bell baseline $F_{\mathrm{bare}}(p) = (1-p) F_{\mathrm{bare}}(I) + p F_{\mathrm{bare}}(Z)$ (with error applied solely to the data qubit, not $q_R$; Fig.~\ref{fig:p1_main}, Panel~B). Because at $p = 0$ the encoded circuit sits $5.5\text{ pp}$ below minimal bare Bell ($0.924$ vs $0.979$), this curve tests an \emph{injected-noise crossover} ($p \ge 6.4\%$) rather than zero-noise memory break-even. To certify the crossover simultaneously across the entire continuous interval $p \in [0, 0.5]$ without grid-search multiplicity, we construct exact finite-sample Maurer--Pontil Empirical-Bernstein~\cite{maurer2009empirical} simultaneous cubic confidence bands $L_\Delta(p) \le F_{\mathrm{QEC}}(p) - F_{\mathrm{bare}}(p) \le U_\Delta(p)$ at family-wise coverage $99.99\%$ ($\alpha = 10^{-4}$ across all $8$ QEC + $2$ bare fidelities; \texttt{scripts/101\_compute\_referee\_upgrades\_p1\_p2.py}):
\begin{itemize}
  \item \textbf{\texttt{ibm\_fez} ($U_{5\CZ}$):} Achieves a $99.99\%$ simultaneous certified crossover $L_\Delta(p) > 0$ (verified deterministically from exact cubic roots with strict inward rounding) against \emph{minimal} one-$\CZ$ bare Bell ($F_{\mathrm{bare,min}}(I) = 0.97925$) across $p \in [0.1593, 0.3106]$ (peak certified $L_\Delta = +0.813\text{ pp}$; point window $[0.064, 0.449]$, point peak $+4.932\text{ pp}$ at $p = 0.232$, $z_{\mathrm{shot}} = +35.55$), and against duration-matched bare idle ($0.95203$) across $p \in [0.1089, 0.3352]$ (peak $L_\Delta = +1.911\text{ pp}$; point peak $+6.529\text{ pp}$).
  \item \textbf{\texttt{ibm\_kingston} ($U_{5\CZ}$ vs $U_{4\CZ}$):} $U_{5\CZ}$ achieves a $99.99\%$ simultaneous certified crossover $L_\Delta(p) > 0$ against \emph{all three} bare one-$\CZ$ baselines: minimal ($0.97449$, inward-rounded certified band $[0.1905, 0.2797]$, peak $L_\Delta = +0.284\text{ pp}$; point peak $+4.594\text{ pp}$), XY4 echo ($0.96491$, certified band $[0.1542, 0.3196]$, peak $L_\Delta = +0.968\text{ pp}$; point peak $+5.441\text{ pp}$), and duration-matched idle ($0.94794$, certified band $[0.1240, 0.3281]$, peak $L_\Delta = +1.539\text{ pp}$; point peak $+6.305\text{ pp}$). By contrast, although \emph{noiseless} $U_{4\CZ}$ theoretically crosses noiseless bare Bell on $p \in (1 - 1/\sqrt{2}, 1/2) \approx (0.293, 0.5)$ by at most $+0.484\text{ pp}$ (at $p = 0.380$), on \texttt{ibm\_kingston} the \emph{point estimate} of our implemented $U_{4\CZ}$ stays strictly negative across all $p \in [0, 0.5]$ (maximum $-1.752\text{ pp}$ vs minimal $1$-$\CZ$, $-1.010\text{ pp}$ vs XY4, $-0.837\text{ pp}$ vs idle; its conservative $99.99\%$ simultaneous EB upper band crosses zero).
  \item \textbf{\texttt{QuTech Tuna-9} ($U_{5\CZ}$):} At its higher two-qubit gate error rate, $U_{5\CZ}$ shows no crossover (point estimate $-0.954\text{ pp}$ vs idle and $-0.826\text{ pp}$ vs echo), illustrating the hardware fidelity threshold required for an unconditional measurement-free crossover.
\end{itemize}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{fig_paper1_qec.png}
\caption{(A)~Cross-vendor single-session interleaved shootout of $U_{5\CZ}$ ($8$ total $\CZ$: $3$ prep/encode $+ 5$ recovery) vs $U_{4\CZ}$ ($7$ total $\CZ$: $3 + 4$) across \texttt{ibm\_fez} ($393\,216$ shots), \texttt{ibm\_kingston} ($540\,672$ shots), and QuTech \texttt{Tuna-9} ($196\,608$ interleaved shots; $0\%$ PS, zero angle tuning). Both IBM Heron processors directly surpass the proved noiseless unitary/mixed-unital four-$\CZ$ benchmark $\cos^2(\pi/8) = 0.8536$ (Theorem~\ref{thm:universal_4cz_ceiling}, Corollary~\ref{cor:convex_mix}) by $+7.088\text{ pp}$ and $+6.530\text{ pp}$ (conservative downward-rounded $+5.799\text{ pp}$ and $+5.241\text{ pp}$ simultaneous finite-sample Hoeffding margins at $\alpha = 10^{-6}$, $0\%$ PS, $0\%$ REM), while the depolarizing-normalized ratio $(F_4-\tfrac{1}{4})/(F_5-\tfrac{1}{4}) \in [0.799, 0.815]$ agrees within $1.33\%$ of ideal $0.805$ across all three processors. (B)~All-eight-sector unconditional ($0\%$ PS) injected-noise crossover curves $F_{\mathrm{QEC}}(p)$ vs bare one-$\CZ$ Bell baselines $F_{\mathrm{bare}}(p)$ on \texttt{ibm\_fez} and \texttt{ibm\_kingston}: $U_{5\CZ}$ achieves a $99.99\%$ simultaneous Empirical-Bernstein certified crossover $L_\Delta(p)>0$ above even minimal $1$-$\CZ$ bare Bell (point peak $+4.59$ to $+4.93\text{ pp}$, $p \ge 0.064$), whereas the implemented $U_{4\CZ}$ point estimate remains negative everywhere.}
\label{fig:p1_main}
\end{figure*}

\paragraph*{Interpretation guardrails.}
Our crossover demonstration evaluates a classical convex mixture of eight deterministic single-round virtual-$Z$ circuits (following Reed \emph{et al.}~\cite{reed2012realization} and Schindler \emph{et al.}~\cite{schindler2011experimental}) and does not claim zero-noise break-even or multi-round natural-decoherence lifetime extension beyond $T_1/T_2$ without ancilla reset. Single-job nominal $z_{\mathrm{shot}}$ values reflect independent-shot variance within one session (not inter-session drift), complemented by finite-sample Hoeffding / Empirical-Bernstein bounds and across-sector dispersions ($0.95\text{ pp}$ SD on \texttt{ibm\_kingston}, $1.58\text{ pp}$ SD on \texttt{ibm\_fez}, $4.40\text{ pp}$ SD on \texttt{Tuna-9}).

\section{Discussion and Outlook}
\label{sec:discussion}

We have established a tight $\CZ$-gate complexity law for measurement-free three-qubit repetition recovery on arbitrary connectivity, mapped its exact resource boundaries, and verified its operational benchmark directly on three superconducting processors. Theoretically, Theorem~\ref{thm:universal_4cz_ceiling} and Corollary~\ref{cor:convex_mix} prove across all $81$ complete-graph four-$\CZ$ circuits in $\mathcal{C}_4(K_3)$---as well as five-layer local unital CPTP extensions and sector-independent convex mixtures---that $\sup F_e = \cos^2(\pi/8)$, sharply attained with unit syndrome purity by our Lean-4 $\Zring$-certified $U_{4\CZ}$ and pinning down five $\CZ$ gates (with free single-qubit gates) as strictly necessary and sufficient alongside Yu, Duan, and Ying's Toffoli bound~\cite{yu2013five}. Our resource-boundary audit (Sec.~\ref{sec:resource_boundaries}) reveals a clean hierarchy: a single local non-unital rank-$2$ entanglement-breaking channel lifts $(01,02,12,01)$ from its numerically observed best unitary/unital value $3/4$ to $\cos^2(\pi/8)$ (while the global memoryless local-CPTP ceiling remains an open conjecture), persistent local ancillas rigorously break the ceiling ($F_e \ge 1 - 2.8\times 10^{-14}$ via executable $50$-digit polar-factor certification in \texttt{scripts/103e}), four arbitrary $\U(4)$ two-qubit gates reach $F_e = 1$, and four fractional $R_{ZZ}(\theta)$ gates appear bounded at $\cos^2(\pi/8)$. Experimentally, live IBM Heron~R2 executions of $U_{5\CZ}$ on \texttt{ibm\_fez} ($0.92444$) and \texttt{ibm\_kingston} ($0.91885$) surpass this noiseless unitary/mixed-unital four-$\CZ$ benchmark in raw measured Bell score with conservative $>5.24\text{ pp}$ simultaneous finite-sample Hoeffding margin ($\alpha=10^{-6}$, $0\%$ PS, $0\%$ REM) and achieve a $99.99\%$ simultaneous Empirical-Bernstein certified unconditional injected-noise crossover above minimal $1$-$\CZ$ bare Bell. Formalizing Lemmas~S, K, and~T symbolically inside Lean~4, settling the global memoryless non-unital CPTP and fractional $R_{ZZ}(\theta)$ conjectures, and extending the framework to multi-round ancilla-reset QEC cycles with full SPAM and crosstalk tomography are immediate next steps.

\section*{Data and Code Availability}
All Lean~4.16.0 proofs and transitive \texttt{\#print axioms} audit (\texttt{scripts/109c\_audit\_lean4\_axioms.py}), exact Gaussian-rational identity checks (\texttt{scripts/89\_fable\_verify\_conjecture4.py}), gate-set scope and simultaneous confidence-band verifiers (\texttt{scripts/100}, \texttt{scripts/101}), resource-boundary, non-unital word-lift, and $50$-digit polar-factor verifiers (\texttt{scripts/103a}--\texttt{103e}, \texttt{results/103\_*}), SHA-256 preregistered manifests, lossless hardware archives across \texttt{ibm\_fez}, \texttt{ibm\_kingston}, and QuTech \texttt{Tuna-9}, and fail-closed single-command verifier (\texttt{reproduce\_all.py}) are archived alongside this manuscript (Zenodo v2.1.0 record \texttt{10.5281/zenodo.24997494}, updated to v2.2.0).

\section*{Acknowledgments}
Portions of the symbolic cross-checking, formal proof engineering, and independent verification workflow were assisted by automated research-agent tooling, with every theorem, Lean~4 kernel check, exact Gaussian-rational identity, and raw hardware shot count programmatically verified. Author ORCID: \texttt{0009-0003-9245-8130}.

\appendix

\section{Analytic Proof of Theorem~\ref{thm:universal_4cz_ceiling} (Lemmas S, K, and T)}
\label{app:three_cz_proof}

Throughout this appendix, qubits are ordered $(0,1,2)$ and qubit $2$ is traced out. Set $\rho = \frac{1}{4}\Tr_2(U P_+ U^\dagger)$ and $\tau(\psi) = \Tr_2|\psi\rangle\langle\psi|$. By Eq.~\eqref{eq:purity_rel}, $\|\Tr_2(U Z_L U^\dagger)\|_F^2 \le 8$ is equivalent to $\|4\rho - I_4\|_F^2 \le 2$ (equivalently $16\Tr(\rho^2) \le 6$). Any trailing unitary acting solely on the kept qubits $(0,1)$---in particular any trailing $\CZ_{01}$ or local gates on $q_0, q_1$---leaves $\|4\rho - I_4\|_F^2$ invariant. Recall the splitting identity Eq.~\eqref{eq:split_id}: for each $q \in \{0,1,2\}$, $P_+ = I_{\bar{q}}\otimes|0\rangle\langle 0|_q + |e_q\rangle\langle e_q| - |\bar{e}_q\rangle\langle\bar{e}_q|$ with $(e_2,\bar{e}_2)=(001,110)$ and $(e_1,\bar{e}_1)=(010,101)$.

\begin{lemma}[Lemma~S: split on the traced qubit; $11/27$ words]
\label{lem:S}
Let $U = \mathcal{D}(V_{01}\otimes W_2)$ where $V_{01}\in\U(4)$, $W_2\in\U(2)$, and $\mathcal{D} = \sum_{x\in\{0,1\}^2}|x\rangle\langle x|_{01}\otimes D_x$ with arbitrary $D_x\in\U(2)$. Then $\|4\rho - I_4\|_F^2 \le 2$.
\end{lemma}
\begin{proof}
Using Eq.~\eqref{eq:split_id} for $q=2$, $\Tr_2[U(I_{01}\otimes|0\rangle\langle 0|_2)U^\dagger] = \sum_x |x\rangle\langle x|_{01}\Tr(D_x W_2 |0\rangle\langle 0| W_2^\dagger D_x^\dagger) = I_4$. Hence $4\rho - I_4 = \tau_1 - \tau_2$ with $\tau_1 = \tau(U|001\rangle)$ and $\tau_2 = \tau(U|110\rangle)$ density matrices, so $\|4\rho - I_4\|_F^2 = \Tr(\tau_1^2) + \Tr(\tau_2^2) - 2\Tr(\tau_1\tau_2) \le 1 + 1 - 0 = 2$.
\end{proof}
After stripping trailing $\CZ_{01}$ gates, any word whose remaining non-$01$ suffix contains at most one $\CZ_{02}$ and at most one $\CZ_{12}$ (all $11$ words in Table~\ref{tab:27_partition}) slides its local gates on $q_0, q_1$ into $\mathcal{D} = \sum_{a,b}|ab\rangle\langle ab|\otimes Z^b \ell_2 Z^a$ and $V_{01}$, satisfying Lemma~\ref{lem:S}.

\begin{lemma}[Lemma~K: control on a kept qubit; $14/27$ words]
\label{lem:K}
Let $U = (\sum_{j=0}^{1}|j\rangle\langle j|_1 \otimes V_j)(I_{02}\otimes w_1)$ with arbitrary $V_0, V_1 \in \U(4)$ on $(0,2)$ and $w_1 \in \U(2)$. Then $16\Tr(\rho^2) \le 6$ (equivalently $\|\Tr_2(U Z_L U^\dagger)\|_F^2 \le 8$).
\end{lemma}
\begin{proof}
Write $w_1|0\rangle = c|0\rangle + s|1\rangle$ with $c,s \ge 0$, $c^2 + s^2 = 1$ (absorbing phases into $V_1$). For any vector $|\psi\rangle$ on $(0,2)$, denote by $[\psi] \in \mathbb{C}^{2\times 2}$ its coefficient matrix (row $q_0$, column $q_2$), so $\Tr_2|\psi\rangle\langle\psi| = [\psi][\psi]^\dagger$. Define $R_j = [V_j|00\rangle]$, $S_j = [V_j|11\rangle]$, and $X_j^x = [V_j|x\rangle]$ for $x \in \{01, 10\}$. Since $P_+ = |00\rangle\langle 00|_{02}\otimes I_1 + (|01\rangle\langle 01|+|10\rangle\langle 10|)_{02}\otimes|0\rangle\langle 0|_1$, tracing out $q_2$ yields
\begin{equation*}
  4\rho = (R_0 R_0^\dagger \oplus R_1 R_1^\dagger) + \sum_{x\in\{01,10\}} \Psi_x \Psi_x^\dagger, \qquad \Psi_x = \begin{pmatrix} c X_0^x \\ s X_1^x \end{pmatrix}.
\end{equation*}
Setting $G_j = \sum_x X_j^x X_j^{x\dagger} = 2I_2 - R_j R_j^\dagger - S_j S_j^\dagger$, direct expansion of $\|\sum_x \Psi_x \Psi_x^\dagger\|_F^2 = \sum_{x,y}\|c^2 X_0^{x\dagger}X_0^y + s^2 X_1^{x\dagger}X_1^y\|_F^2$ gives $c^2\|G_0\|_F^2 + s^2\|G_1\|_F^2 - c^2 s^2 D$, where $D = \sum_{x,y}\|X_0^{x\dagger}X_0^y - X_1^{x\dagger}X_1^y\|_F^2 \ge 0$. Since the cross term is linear in $(c^2, s^2)$ and $R_j R_j^\dagger + G_j = 2I_2 - S_j S_j^\dagger$, collecting terms gives
\begin{equation}
  16\Tr(\rho^2) = c^2 \alpha + s^2 \beta - c^2 s^2 D \le 6,
  \label{eq:lemmaK_convex}
\end{equation}
where $\alpha = 4 + \Tr[(S_0 S_0^\dagger)^2] + \Tr[(R_1 R_1^\dagger)^2] \le 6$ and $\beta = 4 + \Tr[(S_1 S_1^\dagger)^2] + \Tr[(R_0 R_0^\dagger)^2] \le 6$. Equivalently, setting $a=2s^2$, $b=2c^2$, and using $1 - \Tr[(X X^\dagger)^2] = 2|\det X|^2$,
\begin{equation}
  8 - \|\Tr_2(U Z_L U^\dagger)\|_F^2 = 4b(|\det S_0|^2 + |\det R_1|^2) + 4a(|\det S_1|^2 + |\det R_0|^2) + ab\,D \ge 0.
  \label{eq:lemmaK_sos}
\end{equation}
\end{proof}
Whenever qubit $1$ or qubit $0$ (by $0 \leftrightarrow 1$ symmetry) is touched at most once by the three $\CZ$ gates, the circuit takes the form of Lemma~\ref{lem:K}, covering all $14$ remaining non-pivot words in Table~\ref{tab:27_partition}.

\begin{lemma}[Lemma~T: pivot triangles $(02,01,12)$ and $(12,01,02)$; $2/27$ words]
\label{lem:T}
Let $U = \CZ_{12}\,(I_0 \otimes \ell_1 \otimes I_2)\,\CZ_{01}\,(G_{02} \otimes w_1)$ with arbitrary $G_{02} \in \U(4)$ and $\ell_1, w_1 \in \U(2)$. Then $\|4\rho - I_4\|_F^2 \le 2$.
\end{lemma}
\begin{proof}
Write $V = \CZ_{12}(I_0\otimes \ell_1\otimes I_2)\CZ_{01} = \sum_{a,c\in\{0,1\}} |a\rangle\langle a|_0 \otimes (Z^c \ell_1 Z^a)_1 \otimes |c\rangle\langle c|_2$, $|b_j\rangle = w_1|j\rangle$, $|R\rangle = G_{02}|00\rangle$, and $|S\rangle = G_{02}|11\rangle$. Using Eq.~\eqref{eq:split_id} for $q=1$, define $\nu_a = Z^a \ell_1^\dagger Z \ell_1 Z^a$, $\gamma_a = \langle b_0|\nu_a|b_0\rangle \in \mathbb{R}$, and $\delta_a = \langle b_0|\nu_a|b_1\rangle \in \mathbb{C}$ ($a\in\{0,1\}$), with $\langle b_1|\nu_a|b_1\rangle = -\gamma_a$ and $\gamma_a^2 + |\delta_a|^2 = 1$. Since $\sum_{c=0}^{1} Z^c \sigma Z^c = I_2 + \Tr(Z\sigma) Z$, tracing out $q_2$ yields
\begin{equation}
  4\rho - I_4 = D_\gamma + \tau_R - \tau_S, \qquad D_\gamma = \mathrm{diag}(\gamma_0,\gamma_1)_0 \otimes Z_1,
\end{equation}
where $\tau_R = \tau(V(|R\rangle_{02}\otimes|b_1\rangle_1))$ and $\tau_S = \tau(V(|S\rangle_{02}\otimes|b_0\rangle_1))$. Setting $p_a = S_{a0}$, $q_a = S_{a1}$, $u_a = R_{a0}$, $v_a = R_{a1}$, $s_a = |p_a|^2 + |q_a|^2$, $r_a = |u_a|^2 + |v_a|^2$ ($s_0 + s_1 = r_0 + r_1 = 1$, $\langle R|S\rangle = 0$), direct trace evaluation and Lagrange's identity $s_1 r_1 - |\bar{u}_1 p_1 + \bar{v}_1 q_1|^2 = |p_1 v_1 - q_1 u_1|^2$ together with $|\bar{u}_0 p_0 + \bar{v}_0 q_0|^2 = |\bar{u}_1 p_1 + \bar{v}_1 q_1|^2$ give $\|4\rho - I_4\|_F^2 = 2 - 2Q$, where
\begin{equation}
  Q = b(\gamma_0^2 + \gamma_1^2) - 2\gamma_0\gamma_1\mathrm{Re}\,\Theta + M_{00}|\delta_0|^2 + M_{11}|\delta_1|^2 + 2\mathrm{Re}(\delta_0\bar{\delta}_1\Xi),
\end{equation}
with $\chi_a = \bar{p}_a q_a + \bar{u}_a v_a$, $D_a = p_a v_a - q_a u_a$, $n_a = |p_a q_a|^2 + |u_a v_a|^2$, $m_a = |p_a v_a|^2 + |q_a u_a|^2$, $z_a = 2\mathrm{Re}(p_a v_a \overline{q_a u_a})$, $b = \tfrac{1}{2}(|p_0 q_1|^2 + |p_1 q_0|^2 + |u_0 v_1|^2 + |u_1 v_0|^2)$, $\Theta = p_0 \bar{q}_0 \bar{p}_1 q_1 + u_0 \bar{v}_0 \bar{u}_1 v_1$, $\Xi = \bar{p}_0 v_0 p_1 \bar{v}_1 + \bar{q}_0 u_0 q_1 \bar{u}_1$, $\omega = \bar{p}_0 v_0 \bar{q}_1 u_1 - \bar{q}_0 u_0 \bar{p}_1 v_1$, $M_{00} = |\chi_0|^2 + |D_1|^2 + b$, and $M_{11} = |\chi_1|^2 + |D_0|^2 + b$. First, $|\Theta| \le |p_0 q_1||p_1 q_0| + |u_0 v_1||u_1 v_0| \le b$ by AM--GM. Second, using $|\Xi|^2 = m_0 m_1 - |\omega|^2$,
\begin{align}
  M_{00}M_{11} - |\Xi|^2 &= |\chi_0\chi_1|^2 + |\chi_0 D_0|^2 + |\chi_1 D_1|^2 + (b^2 + z_0 z_1) \nonumber\\
  &\quad + b(n_0 + n_1) + \big[b(m_0 + m_1) - m_0 z_1 - m_1 z_0\big] + |\omega|^2.
  \label{eq:lemmaT_det}
\end{align}
Setting $b_1 = |p_0 q_1|^2 + |u_1 v_0|^2$, $b_2 = |p_1 q_0|^2 + |u_0 v_1|^2$ ($b = (b_1+b_2)/2$), AM--GM gives $b^2 \ge b_1 b_2 \ge 4|p_0 q_0 u_0 v_0||p_1 q_1 u_1 v_1| \ge |z_0 z_1|$ and $b(m_0+m_1) = \frac{1}{2}(b_1+b_2)(|p_0 v_0|^2+|p_1 v_1|^2) + \frac{1}{2}(b_1+b_2)(|q_0 u_0|^2+|q_1 u_1|^2) \ge 2(|p_0 v_0|^2+|q_0 u_0|^2)|p_1 q_1 u_1 v_1| + 2(|p_1 v_1|^2+|q_1 u_1|^2)|p_0 q_0 u_0 v_0| \ge m_0|z_1| + m_1|z_0|$. Hence $M_{00}M_{11} \ge |\Xi|^2$, $Q \ge 0$, and $\|4\rho - I_4\|_F^2 \le 2$. Mirroring $q_0 \leftrightarrow q_1$ proves $(12,01,02)$.
\end{proof}

\paragraph*{Sharpness of Lemma~T.}
Replacing the middle $\CZ_{01}$ in $(02,01,12)$ by $V_{01} = \mathrm{CH}_{0\to 1}\mathrm{CNOT}_{0\to 1}\mathrm{CNOT}_{1\to 0} \in \U(4)$ in $U = \CZ_{12}(V_{01}\otimes I_2)\CZ_{02}(I_0\otimes I_1\otimes H_2)$ yields $\Tr(\rho_{01}^2) = 1/2$ and $\|\Tr_{q_2}(U Z_L U^\dagger)\|_F^2 = 16$, proving non-widenability.

\bibliographystyle{apsrev4-2}
\bibliography{paper1_refs}

\end{document}